\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=26.5mm,top=28mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage{amssymb}
\usepackage{tikz}
\usepackage[hidelinks,bookmarksnumbered,pdfusetitle]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{claim}[thm]{Claim}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newtheorem{ex}[thm]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F_2}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ind}[1]{\one_{#1}}
\newcommand{\cl}[1]{[\ind{#1}]}
\newcommand{\wind}{\mathop{\rm wind}\nolimits}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\I}{\mathrm{I}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\III}{\mathrm{III}}
\newcommand{\block}{\mathcal D}
\newcommand{\de}{\varepsilon}
\newcommand{\secref}[1]{\S\ref{#1}}
\newcommand{\pf}[1]{\smallskip\noindent\emph{#1.}\enspace\ignorespaces}
\renewcommand{\S}{\ensuremath{\mathsection}}

\allowdisplaybreaks[2]
\title{The topological Tverberg conjecture in the plane}
\date{}
\thanks{Most of the proof and the exposition were generated by OpenAI's ChatGPT
in the course of a mathematical discussion. The proposed proof has yet to be
independently verified.}
\begin{document}
\begin{abstract}
Let $r\ge 2$ be an integer. We propose a proof that for any continuous
map of the $(3r-3)$-simplex to the plane there are $r$ pairwise disjoint
faces whose images have a common point. We consider the winding numbers
of the triangles of a drawing of $K_{3r-2}$. Assuming that there is no
winding partition, we construct a two-sheeted covering of the plane
punctured at the vertices of the drawing. The covering is trivial over a
small circle around each vertex and nontrivial over a large circle.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Denote by $\Delta^N$ the $N$-dimensional simplex. All maps in this
paper are continuous. We consider the following particular case of the
topological Tverberg conjecture.

\begin{thm}\label{main}
For any integer $r\ge 2$ and any map $f\colon\Delta^{3r-3}\to\R^2$
there are pairwise disjoint faces $\sigma_1,\ldots,\sigma_r$ of
$\Delta^{3r-3}$ such that
\[
             f(\sigma_1)\cap\ldots\cap f(\sigma_r)\ne\varnothing.
\]
\end{thm}

For affine maps this is the two-dimensional case of Tverberg's
theorem~\cite{Tv}. An earlier result of Birch~\cite{Bi} asserts that
any $3r$ points in the plane can be partitioned into $r$ triples such
that the convex hulls of the triples have a common point.

The topological Tverberg conjecture asks if the analogue of
Theorem~\ref{main} holds for maps $\Delta^{(d+1)(r-1)}\to\R^d$,
see~\cite{BB}, \cite[Problem~84]{GS}. For $r$ a prime this was proved
by B\'ar\'any, Shlosman and Sz\H ucs~\cite{BSS}, and for $r$ a prime
power by \"Ozayd{\i}n~\cite{Oz} and Volovikov~\cite{Vo}.
For any other $r$ and sufficiently large $d$ the answer is negative.
The first counterexamples were obtained by Frick~\cite{Fr} using
the results of \"Ozayd{\i}n and Mabillard--Wagner~\cite{MW} and the
constraint method~\cite{BFZ}. See also~\cite{BFZ2,AMSW,AKS}.
E.g., for $r=6$ there is a map $\Delta^{70}\to\R^{13}$ having no
six-fold point on pairwise disjoint faces~\cite{AMSW}. The first
case of Theorem~\ref{main} left open by the prime power theorem
asks whether such a map exists from $\Delta^{15}$ to $\R^2$. For the related question
with more vertices and arbitrary $r$ see~\cite{FS}, including the
erratum to Theorem~1.1 there.

Let us state the result about drawings of complete graphs which we
use to prove Theorem~\ref{main}. This is the planar winding number
conjecture of Sch\"oneborn and Ziegler~\cite{Sc,SZ}, see in particular
\cite[Example~1.9]{SZ} and \cite[Conjecture~2.3.3]{Sk}.

By a \emph{drawing} of a graph we mean a general position PL map of
the graph to the plane. I.e., the images of the vertices are distinct,
no edge passes through the image of a vertex other than its ends, and
away from the vertices the only multiple points are transversal double
points. In particular, we allow self-intersections of edges and
intersections of adjacent edges. We say that a triangle \emph{winds
around} a point $x$ if its image misses $x$ and has nonzero winding
number about $x$. Disjointness always refers to the graph.

\begin{thm}\label{drawing}
Let $r\ge 6$. In any drawing of $K_{3r-2}$ either
\begin{itemize}
\item $r-1$ triangles wind around a vertex, or
\item $r-2$ triangles wind around an intersection point of two edges.
\end{itemize}
In either case all the triangles, the vertex or the two edges in
question are pairwise disjoint.
\end{thm}

\begin{proof}[Proof of Theorem~\ref{main} modulo Theorem~\ref{drawing}]
For $r\le5$ the assertion follows from the prime power case.
Let $r\ge6$. Approximate the restriction of $f$ to the 1-skeleton
by a sequence of drawings. Applying Theorem~\ref{drawing} and passing
to a subsequence we may assume that the faces in the conclusion of
the theorem are the same for all the drawings. We may also assume
that the corresponding points $x_n$ converge to a point $x$.

Clearly $x$ belongs to the image under $f$ of the vertex or of both
edges in question. Let $\sigma$ be one of the triangular faces. If
$x\notin f(\partial\sigma)$, the winding number of $f|_{\partial\sigma}$
about $x$ is nonzero. Indeed, after translations by $-x_n$ the
polygonal curves converge uniformly to $f|_{\partial\sigma}-x$ and
hence for $n$ sufficiently large are homotopic to it in
$\R^2\setminus\{0\}$. Thus $x\in f(\sigma)$, since otherwise
$f|_{\partial\sigma}$ would be null-homotopic in $\R^2\setminus\{x\}$.
\end{proof}

\begin{rem}
We use only the above implication. There is a difficulty with the
converse for a given drawing. A closed curve can have winding number
zero about each of two points and still every filling of the curve
contains at least one of the points. Take, e.g., the commutator of the
two generators of the fundamental group of the twice punctured plane.
See the discussion in~\cite[Example~3.1]{SZ}.
\end{rem}

\subsection*{Idea of the proof of Theorem~\ref{drawing}}
Put $k=r-1$. There are $3k+1$ vertices. Suppose that neither of
the two conclusions of Theorem~\ref{drawing} holds.

Fix a point $x$ outside the drawing. Take a ray from $x$ in general
position with respect to the drawing. Color an edge red if it
intersects the ray an odd number of times. As the ray passes a
vertex, all the edges incident to this vertex change color. Let us
allow this operation, called \emph{switching}, at an arbitrary set
of vertices. Switching on a set and on its complement gives the same
coloring. Conversely, if two sets give the same coloring, their
symmetric difference contains either both or neither of the ends of
every edge. Thus the sets coincide or are complementary.

We would like to switch so that there are no $k+1$ disjoint red
edges. Why $k+1$?
Suppose, e.g., that $x$ is very close to a vertex $v$. By assumption
the other $3k$ vertices cannot be partitioned into $k$ triangles
winding around $v$. We shall see that, by switching, we can arrange
that there are no $k$ disjoint red edges missing $v$. Adding all the
edges incident to $v$ increases the matching number by at most one.

It would be convenient if this determined the set up to taking
the complement. This is asking too much. Already in the above
example we are free to switch or not to switch at $v$. We show
that whenever there are any choices, they split naturally into
two classes. Complementary sets are in different
classes and two sets differing by one element are in the same class.

Let us move $x$ along a large circle keeping the direction of the
ray fixed. The ray sweeps past each vertex once. Thus a set at which
we switch is replaced by its complement. On the other hand, going
around a small circle centered at $v$ we can keep our choice at every
vertex except $v$. So the two classes are interchanged in the former
case and are preserved in the latter. This is impossible provided
we can consistently identify the pairs of classes as $x$ crosses
the edges of the drawing.

There is one more difficulty. It may happen that \emph{for every}
choice of the set there are $k+1$ disjoint red edges. A substantial
part of the proof consists in describing the colorings for which this
happens and in finding a substitute for the two classes in this case.

In \secref{geometry} we prove Theorem~\ref{drawing} modulo three
lemmas. In \secref{compare} we construct the two classes. In
\S\S\ref{marking}--\ref{moves} we describe the exceptional colorings
and in \secref{transport} we show that going around a crossing does
not interchange the two classes. The passage from winding numbers to
matchings is independent of the rest of the proof and is given in
\secref{packing}.
\section{Proof of Theorem~\ref{drawing} modulo lemmas}\label{geometry}

\subsection*{Switching}
Let $V$ be a finite set. We identify the edges of $K_V$ with the
two-element subsets of $V$. In particular, $V\setminus e$ denotes
the set obtained from $V$ by deleting both ends of $e$.

Let $c_{ij}=-c_{ji}\in\Z$ be assigned to the oriented edges of $K_V$.
By \emph{switching} we mean replacing $c$ by $c^b$, where
\[
             c^b_{ij}=c_{ij}+b_i-b_j,\qquad b\in\Z^V.
\]
Clearly $c_{ij}+c_{jl}+c_{li}$ does not change under switching.
Call the triple $ijl$ \emph{active} if this sum is nonzero.
A matching is a collection of pairwise disjoint edges. Denote by
$\nu(G)$ the maximal cardinality of a matching in a graph $G$.

\begin{lem}[Packing Lemma]\label{pack}
Let $m$ be the maximal number of pairwise disjoint active triples.
If $|V|\ge 3m+3$, then for some $b\in\Z^V$ we have
\[
                \nu\big(\{ij:c^b_{ij}\ne0\}\big)=m.
\]
\end{lem}

The inequality $\ge m$ holds for every $b$. Indeed, each active
triple contains an edge with a nonzero label. The opposite inequality
is proved in \secref{packing}.

Except in the proof of the Packing Lemma, we shall work with labels
$a_{ij}=a_{ji}\in\F$. We use the same notation $a^b$ for switching
by $b\in\F^V$. I.e., $a^b_{ij}=a_{ij}+b_i+b_j$. To switch on
$U\subset V$ means to switch by the characteristic function $\ind U$.
In terms of the graph of edges labeled 1 this is Seidel switching,
see~\cite{Se}. For switching with group-valued labels see~\cite{Za}.
A triple with sum of labels 1 is called \emph{odd}.

We shall sometimes leave the labels of certain pairs unspecified.
We call these pairs \emph{marked}. Denote by $G_b$ the graph on $V$
whose edges are the marked pairs and the pairs $ij$ with $a^b_{ij}=1$.
For $Y\subseteq V$ put
\[
              \mu(Y)=\min_{b\in\F^Y}\nu(G_b[Y]).
\]
Here and below we restrict the labels and marks to $Y$ when computing
$\mu(Y)$. Thus $\mu(Y)\le m$ means that \emph{one and the same}
switch works for all assignments of the marked labels. Indeed, for
a fixed $b$ one can assign the labels so that all marked pairs are
edges of $G_b$ after switching.

\subsection*{Changing one label}
Suppose $|V|=3m+1$ or $3m+2$. Call a pair $e$ \emph{admissible} if
\begin{equation}\label{adm}
                     \mu(V\setminus e)\le m-1.
\end{equation}
The marks with both ends outside $e$ are kept in~\eqref{adm}.
Write $a+e$ for the labeling obtained from $a$ by changing the
label of $e$. We call this change a \emph{flip}. Clearly the
admissibility of $e$ is independent of its own label.

\begin{lem}[Marking Lemma]\label{propag}
Let $|V|=3m+2$, $m\ge4$, and $\mu(V)\le m$. If we mark an
admissible pair, we still have $\mu(V)\le m$.
\end{lem}

We shall see in \secref{marking} what goes wrong with the Marking
Lemma if $|V|=3m+1$. The next lemma is the substitute we need in
this case.

Let $|V|=3k+1$, $k\ge5$. Call $b\in\F^V$ \emph{good} for $a$ if
$\nu(G_b)\le k$. Consider all unmarked labelings obtained from
the zero labeling by switches and flips of admissible pairs.
A \emph{square} consists of the four labelings
\begin{equation}\label{sq}
                  a,\quad a+e,\quad a+e+h,\quad a+h
\end{equation}
in this cyclic order, where $e\ne h$.

\begin{lem}[Two Sheets Lemma]\label{two}
To each such labeling $a$ one can assign a two-element set $S(a)$.
To each switch and to each admissible flip one can assign a bijection
of the corresponding sets satisfying the following conditions.
\begin{itemize}
\item[(a)] The bijections for switches compose by addition and commute
with the bijections for flips. Reversing a flip gives the inverse
bijection.
\item[(b)] If there are good switches, $S(a)$ is a partition of the good
switches into two classes. Denote the class of $b$ by $[b]_a$.
The switches $b$ and $b+\one$ belong to different classes. Two good
switches differing at just one vertex belong to the same class.
\item[(c)] Switching by $s$ takes $[b]_a$ to $[b+s]_{a^s}$. A flip of
$e$ takes $[b]_a$ to $[b]_{a+e}$ whenever $b$ is good for both
labelings.
\item[(d)] Suppose all four flips in~\eqref{sq} are admissible and
starting at $a$ we can mark $e$ and then $h$, each pair being
admissible at the time it is marked. Then the composition of the four
bijections around the square is the identity.
\end{itemize}
\end{lem}

In (a) the assertion about commutation means that the two ways of
going from $a$ to $a^s+e=(a+e)^s$ give the same bijection.
We call the elements of $S(a)$ the \emph{sheets} over $a$.

\subsection*{The labeling corresponding to a point of the plane}
Fix a drawing as in Theorem~\ref{drawing}. Denote the image of $i\in V$
by $p_i$. Choose coordinates so that no segment is vertical and the
vertices, bends and double points have pairwise distinct first
coordinates. Draw the vertical half-line $l_i$ downwards from each
$p_i$.

For a point $x$ outside the drawing and the half-lines let $c_{ij}(x)$
be the algebraic number of intersections of the oriented edge $ij$
with the vertical ray from $x$ upwards. Take intersections from right
to left with sign $+1$. At a bend one can use a small perturbation
of the ray. Then
\begin{equation}\label{wind}
        c_{ij}(x)+c_{jl}(x)+c_{li}(x)=\wind(ijl,x).
\end{equation}
Put $a_{ij}(x)=c_{ij}(x)\pmod 2$.

Observe that when $x$ crosses an edge $e$ we flip $e$, and when
$x$ crosses $l_i$ we switch at $i$, see Figure~\ref{rays}. There
are no other changes. Indeed, as the ray passes a bend, two
intersections of opposite signs appear or disappear, or one
intersection is replaced by another of the same sign.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,scale=.91]
\begin{scope}
\draw[thick] (-1.9,.95)--(1.9,.15);
\node at (1.45,.64) {$e$};
\draw[->,dashed] (-.52,-.19)--(-.52,1.56);
\draw[->,dashed] (.52,1.1)--(.52,1.82);
\draw[->] (-.52,-.19)--(.52,1.1);
\fill (-.52,-.19) circle (1.6pt) node[left] {$x$};
\fill (.52,1.1) circle (1.6pt) node[right] {$x'$};
\node at (0,-.8) {$a(x')=a(x)+e$};
\end{scope}
\begin{scope}[xshift=6.4cm]
\draw[thick] (-1.8,.24)--(0,1.18)--(1.65,.32);
\draw[thick] (0,1.18)--(1.66,1.67);
\draw[densely dotted] (0,1.18)--(0,-.46) node[pos=.53,right] {$l_i$};
\fill (0,1.18) circle (1.7pt) node[above left] {$p_i$};
\draw[->,dashed] (-.8,-.19)--(-.8,1.82);
\draw[->,dashed] (.8,-.19)--(.8,1.82);
\draw[->] (-.8,-.19)--(.8,-.19);
\fill (-.8,-.19) circle (1.6pt) node[left] {$x$};
\fill (.8,-.19) circle (1.6pt) node[right] {$x'$};
\node at (0,-.8) {$a(x')=a(x)^{\ind{\{i\}}}$};
\end{scope}
\end{tikzpicture}
\caption{Moving the starting point of the dashed ray. On the right
the parity changes on every edge incident to $i$.}\label{rays}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{drawing} modulo Lemmas~\ref{pack}--\ref{two}]
Put $k=r-1\ge5$. Suppose the theorem is false for our drawing.
At $p_i$ we consider
only the drawing on $V\setminus\{i\}$, and at a crossing $x$ of
disjoint edges $e,h$ only the one on $V\setminus(e\cup h)$.
These drawings miss the corresponding point, so the labels above
are well defined on them. We have
\begin{align}
  \mu(V\setminus\{i\}) &\le k-1 &&\text{at }p_i,\label{vbound}\\
  \mu(V\setminus(e\cup h)) &\le k-2 &&\text{at }x.\label{xbound}
\end{align}
Indeed, at $p_i$ there are $3k$ vertices left and by~\eqref{wind}
at most $k-1$ disjoint active triples. At $x$ the corresponding
numbers are $3(k-1)$ and at most $k-2$. In either case apply the
Packing Lemma and reduce the resulting labels modulo two.

\pf{Every flip is admissible}
Let us move along a drawn edge $e=ij$, starting at $p_i$, and
consider the drawing on $U=V\setminus e$. At the starting point
$\mu(U)\le k-1$ by~\eqref{vbound}. We claim that this inequality
holds all along $e$, counting a pair $h$ as marked at the instant
we cross its image in the drawing on $U$.

Indeed, $|U|=3(k-1)+2$. At a crossing with $h$ the pair $h$ is
admissible on $U$ by~\eqref{xbound}. By the Marking Lemma with
$m=k-1$ the inequality persists with $h$ marked and hence after
the flip of $h$. Passing through a half-line only switches the labels,
so it does not affect $\mu$. All other crossings are invisible in
the drawing on $U$. This proves the claim and, in particular, the
admissibility of $e$ at every point where we have to flip it.

\pf{Going around a crossing}
Start above the drawing, where all labels are zero. We can reach
any complementary domain of the drawing with the half-lines added
by a path transverse to the arcs and missing their ends and double
points. Hence the Two Sheets Lemma applies. Each time we cross an
arc, identify the two sheets on one side with those on the other
by the bijection for the corresponding flip or switch.

At a crossing of disjoint edges $e,h$, we may mark $h$ first. To mark $e$ next we
need $\mu(U)\le k-1$ with $h$ marked. This is precisely the stronger
assertion just proved. For two adjacent edges the first mark disappears
on deleting the ends of the second edge. Thus (d) applies in both
cases. At a self-intersection we flip the same pair four times.
At a crossing with a half-line we use (a).

Thus the composition around any double point is the identity.
Equivalently, gluing the pairs of sheets across the arcs by the above
bijections gives a two-sheeted covering of
$\R^2\setminus\{p_i:i\in V\}$.

\pf{Going around a vertex}
Extend a switch witnessing~\eqref{vbound} arbitrarily to $i$.
The extended switch is good all along a small circle about $p_i$,
since the edges incident to $i$ add at most one edge to a matching.
More precisely, we may keep the switch unchanged at each flip and
change its $i$th value when we cross $l_i$, by (c). On returning to
the initial point we thus obtain a switch differing from the original
one only at $i$. By (b) we return to the same sheet.

\pf{Going around all vertices}
The covering is therefore trivial, since the small circles, joined
to a base point by paths, generate the fundamental group of the
punctured plane. But a large circle crosses each $l_i$ once and
misses the drawing. Starting with the zero switch above the drawing
we come back with the switch $\one$. By (b) and (c) we have changed
sheets. A contradiction.
\end{proof}

\section{Comparison of two switches}\label{compare}

We begin the proof of the Two Sheets Lemma. In this section we
construct $S(a)$ whenever $a$ admits a good switch. Here is a
simple example of a difficulty one encounters in doing this.

\begin{ex}\label{major}
Let the graph of pairs labeled 1 be the complete tripartite graph
with parts $A,B,C$ of sizes $k,k,k+1$, respectively. Switching on
$A$ isolates $A$, i.e., makes all its vertices isolated. Thus $\ind A$
is good. Similarly $\ind B$ and $\ind C$ are good. It is tempting
to declare two switches equivalent if they agree at the majority of
vertices. But then the three switches above would be pairwise
inequivalent. We shall see that $\ind A$ and
$\ind B$ belong to one class and $\ind C$ to the other.
\end{ex}

We will associate to each good switch $P$ a set $R_P$ of at least
$2k+1$ vertices in such a way that $P+Q$ is constant on $R_P\cap R_Q$
for any two good switches $P,Q$. Thus, to compare three switches,
it will suffice to look at their values at just one vertex.

\subsection*{A decomposition of a graph}
For a graph $G$ on $V$ take a subset $S\subseteq V$ and a partition
$\block$ of $V\setminus S$ into sets called \emph{blocks}, so that
every edge of $G$ either meets $S$ or lies in a block. Clearly
\begin{equation}\label{cost}
       \nu(G)\le |S|+\sum_{D\in\block}\lfloor |D|/2\rfloor .
\end{equation}
We call the right hand side the \emph{cost} of the decomposition.
By the Tutte--Berge formula~\cite[Theorem~24.1]{Sch} equality is
attained for some $S$ and the components of $G-S$ as blocks.

Choose such an $S$ of maximal cardinality. Then each block is
\emph{factor-critical}, i.e., after deleting any one of its vertices
the remaining vertices can be matched in pairs within the block.
Indeed, from a block of even order we can move one vertex to $S$
without increasing the cost. If deleting a vertex of a block of
order $2j+1$ leaves a graph without a perfect matching, this graph
has a decomposition of cost at most $j-1$. Moving the deleted vertex
to $S$ and using this decomposition we again contradict the choice
of $S$. We shall use repeatedly the following consequence. An
independent set in a factor-critical block of order $2j+1>1$ has
at most $j$ vertices. It suffices to delete a vertex outside the
independent set and match the remaining vertices.

\subsection*{The intersection of two decompositions}
We will use the following calculation twice, with $\delta=0$ here
and with $\delta=1$ in \secref{marking}.

Let $|V|=3m+d$, $m\ge4$, $d=1,2$. Let $P,Q$ be two switches of
the same labeling, possibly with marks. Take decompositions of
$G_P,G_Q$ with factor-critical blocks and of costs at most $m,m+\delta$,
respectively, where $\delta=0,1$. Denote the deleted sets by $S,T$
and their cardinalities by $s,t$.
We may also start with $Q$ defined on a subset of $V$. In this
case include the omitted vertices in $T$, paying one for each of
them, and extend $Q$ arbitrarily to $V$.

Call the blocks of the first decomposition rows and those of the
second one columns. Put $L=V\setminus(S\cup T)$. Join two vertices
of $L$ if they are in different rows and in different columns.
Denote the resulting graph on $L$ by $H$. For every edge $ij$ of $H$
we have $a^P_{ij}=a^Q_{ij}=0$. Hence
\begin{equation}\label{agree}
             P+Q\text{ is constant on every component of }H.
\end{equation}

\begin{claim}\label{components}
If $H$ has no edges, $L$ is contained in a row or in a column.
Otherwise all the edges of $H$ are in the same component.
\end{claim}
\begin{proof}
The first assertion is clear. For the second, number the rows and
columns so that the ends of some edge are in the cells $(1,1)$ and
$(2,2)$. Every vertex of any other component belongs to $(1,2)$ or
$(2,1)$. If there is an edge in another component, interchanging the
roles of the two edges we see that $L$ lies in these four cells.
But the two rows together have at most $2m-2s+2$ vertices and the
two columns at most $2m+2\delta-2t+2$. The average of the two bounds
is $2m+\delta+2-s-t<3m+d-s-t\le |L|$.
\end{proof}

Suppose now that $H$ has both an edge and an isolated vertex.
Let $D,C$ be the row and column of this vertex. Then
$L\subset D\cup C$. Put
\[
               X=L\setminus C,\qquad E=D\cap C,\qquad
               Y=L\setminus D .
\]
Thus $H$ is the complete bipartite graph with parts $X,Y$ together
with the isolated vertices $E$, see Figure~\ref{cell}. Both $X$ and
$Y$ are nonempty. Replacing $Q$ by $Q+\one$ if necessary, we may
assume by~\eqref{agree} that $P=Q$ on $X\cup Y$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw (0,0) rectangle (4,1.9);
\draw (1.55,0)--(1.55,1.9) (0,1.05)--(4,1.05);
\node at (.775,2.18) {$C$};
\node at (2.78,2.18) {\small other columns};
\node[left] at (-.08,1.48) {$D$};
\node[left] at (-.08,.51) {\small other rows};
\node at (.775,1.48) {$E$};
\node at (2.78,1.48) {$X$};
\node at (.775,.51) {$Y$};
\node at (2.78,.51) {$\varnothing$};
\begin{scope}[xshift=6cm]
\foreach \x in {0,.6,1.2,1.8}
 \foreach \y in {.3,.9,1.5} \draw[thin] (\x,1.75)--(\y,.15);
\foreach \x in {0,.6,1.2,1.8} \fill (\x,1.75) circle (1.7pt);
\foreach \y in {.3,.9,1.5} \fill (\y,.15) circle (1.7pt);
\foreach \y in {.35,.75,1.15,1.55} \fill (3,\y) circle (1.7pt);
\node[left] at (-.15,1.75) {$X$};
\node[left] at (-.15,.15) {$Y$};
\node[right] at (3.15,.95) {$E$};
\end{scope}
\end{tikzpicture}
\caption{The two partitions restricted to $L$ and the graph $H$.
The blocks $D$ and $C$ themselves may contain vertices outside $L$.}
\label{cell}
\end{figure}

\begin{lem}\label{estimate}
Denote the sums of the costs of the rows other than $D$ and of the
columns other than $C$ by $p$ and $q$, respectively. Then
\begin{equation}\label{est}
                    t+p+q\le 1+2\delta-d.
\end{equation}
If equality holds and $p=q=0$, then
\[
 C\subseteq L,\quad |C|=2(m+\delta-t)+1,\quad
 |D|=2(m-s)+1=2|X|+1.
\]
In this case $P+Q=1$ on $E$ and $a^P_{ij}=1$ for every $i\in E$,
$j\in X$.
\end{lem}

\begin{proof}
We estimate $|X|$ in two ways. On the one hand,
\[
 |X|\ge |L|-|C|\ge 3m+d-s-t-\big(2(m+\delta-t-q)+1\big).
\]
On the other hand, $G_P[X]=G_Q[X]$. Since $X$ misses both $T$ and
$C$, a matching in this graph has at most $q$ edges. Delete a vertex
of $E$ from $D$ and take a perfect matching of the remaining vertices
in $G_P[D]$. At most $q$ edges of the matching cover two vertices of
$X$ each. Hence
\[
                 |X|\le (|D|-1)/2+q\le m-s-p+q .
\]
Comparing the two inequalities we get~\eqref{est}.

In the case of equality all the bounds on $|X|$ are attained.
This gives the first three assertions for $p=q=0$. Moreover, $X$
is independent in $G_P[D]$. Each vertex of $D\setminus X$ has a
neighbor in $X$. Indeed, delete \emph{another} vertex of $D\setminus X$
and use $|D|=2|X|+1$.

Fix $i\in E$. All pairs $ij$, $j\in X$, are unmarked and have
$a^Q_{ij}=0$ since they join distinct columns. Thus
$a^P_{ij}=P_i+Q_i$ for all $j\in X$. We have just seen that at least
one of these labels is 1. Hence all of them are 1.
\end{proof}

\subsection*{The two classes of good switches}
Let $|V|=3k+1$. For every good switch $P$ fix a decomposition as
above with deleted set $S$ and put
\[
 R_P=\begin{cases}
 D,&\text{if some block $D$ has $2k+1$ vertices},\\
 V\setminus S,&\text{otherwise}.
 \end{cases}
\]
Clearly $|R_P|\ge 2k+1$.

\begin{lem}\label{const}
For any two good switches $P,Q$ the function $P+Q$ is constant on
$R_P\cap R_Q$.
\end{lem}
\begin{proof}
Apply the above construction with $m=k$, $d=1$, $\delta=0$.
First let us check that $H$ has an edge. Otherwise, by
Claim~\ref{components} we may assume that $L$ lies in one row $D$.
Then
\[
             3k+1-s-t\le |L|\le |D|\le 2k+1-2s.
\]
Since $t\le k$, we have $s=0$, $t=k$ and $L=D$. Thus $G_Q[D]$
has no edges. It follows that $G_P[D]$ is bipartite, the two parts
being given by the values of $P+Q$. This contradicts
factor-criticality of $D$.

If $H$ is connected, the lemma follows from~\eqref{agree}. Otherwise
by Claim~\ref{components} there is an isolated vertex. Applying
Lemma~\ref{estimate} twice, interchanging the roles of the rows and
columns, we get $s=t=p=q=0$. Thus $D$ and $C$ both have $2k+1$
vertices. This is precisely the reason for the first line in the
definition of $R_P$. We have $R_P\cap R_Q=D\cap C=E$, and $P+Q$
is constant on $E$ by Lemma~\ref{estimate}.
\end{proof}

Denote this constant by $\de(P,Q)$. For any three good switches
$P,Q,F$ we have
\[
               R_P\cap R_Q\cap R_F\ne\varnothing,
\]
since the complement of each set has at most $k$ vertices and
$|V|=3k+1$. Evaluating at any vertex of the intersection we get
\begin{equation}\label{add}
        \de(P,Q)+\de(Q,F)+\de(F,P)=0.
\end{equation}
Hence $\de(P,Q)=0$ defines an equivalence relation. There are exactly
two classes if there is a good switch. Indeed, comparison with a fixed
switch gives at most two classes, and $\de(P,P+\one)=1$.

\subsection*{Independence of the choices}
We give another description of $\de(P,Q)$. It is useful, in
particular, when some labels change.

\begin{claim}\label{cover}
Partition $V$ into the sets $V_0,V_1$ on which $P+Q$ is 0 and 1,
respectively. In each of $G_P,G_Q$ cover all the edges joining
$V_0$ to $V_1$ by at most $k$ vertices. Such covers exist.
The union of any two such covers, one for each graph, contains
exactly one of $V_0,V_1$ in its entirety. The other one is
$V_{\de(P,Q)}$.
\end{claim}

\begin{proof}
For each graph take its deleted set and, from each block, its
smaller intersection with $V_0$ or $V_1$. This gives the required
covers by~\eqref{cost}. Every pair joining $V_0$ to $V_1$ is an edge
of at least one of the two graphs. Hence the union of the covers
contains one of $V_0,V_1$ and, by cardinality, cannot contain both.

The side contained in the union is independent of the covers.
Indeed, change one cover at a time. If the side changes, three
sets of at most $k$ vertices cover $V$.

If $H$ is connected, the two covers we constructed contain $S\cup T$
in their union. Every vertex left uncovered is in $L$, where $P+Q$
is constant. In the remaining case of the proof of Lemma~\ref{const}
the two sides are $E$ and $X\cup Y$. We may take $X$ and $Y$ as
covers for $G_P$ and $G_Q$, respectively. Indeed, $|X|=|Y|=k$ and
the vertices outside $D$ in $G_P$ and outside $C$ in $G_Q$ are
isolated. This leaves $E$ uncovered, as required.
\end{proof}

In particular the classes are independent of the decompositions.
If $P,Q$ differ at one vertex, then $\de(P,Q)=0$, since the other
$3k$ vertices cannot all be covered. Similarly, if $P,Q$ differ
at more than $2k$ vertices, then $\de(P,Q)=1$. This also explains
Example~\ref{major}, since $\ind C$ differs from each of $\ind A$
and $\ind B$ at $2k+1$ vertices.

\begin{cor}\label{common}
Suppose some pairs are marked and there is a switch good even
with the marks. Then the pairs of classes for all assignments of the
marked labels are canonically identified by following any such switch.
\end{cor}
\begin{proof}
Let $P,Q$ be two such switches. Covers chosen with the marks still
work for every assignment. By Claim~\ref{cover} the value of
$\de(P,Q)$ is therefore the same for all assignments.
\end{proof}

In particular a switch good on both sides of a flip is good with
the flipped pair marked. Indeed, on one of the two sides this pair
already belongs to its graph. Finally, replacing $a$ by $a^s$ and
$P,Q$ by $P+s,Q+s$ preserves both graphs and the function $P+Q$.
Thus we have the required action of switches on the two classes.

\section{Proof of the Marking Lemma and the exceptional labelings}\label{marking}

Call an unmarked labeling of $3k+1$ vertices \emph{exceptional}
if it admits no good switch. We describe three types of labelings.
We allow switching and renumbering of the vertices in all three
descriptions. Call a set \emph{clean} if all labels within the set
are zero. Say that a vertex $z$ is \emph{mixed} on a set $G$ if
$a_{zi}$, $i\in G$, take both values.

Start with three disjoint sets $A,B,C$ of $k$ vertices each. Put
ones between different sets and zeros within each set. Make the
following modifications, separately for each type.

\pf{Type I}
Choose the labels within $A$ arbitrarily. Add a vertex $z$ and
choose the labels at $z$ arbitrarily subject to the condition that
$z$ is mixed on each of $A,B,C$ which is clean.

\pf{Type II}
Enlarge $C$ by one vertex, still keeping it clean and putting ones
between it and $A,B$. Choose the labels within $A$ arbitrarily with
at least one 1. Take $b\in B$, $u,v\in C$, $u\ne v$, and flip the
three pairs of $T=\{b,u,v\}$. I.e.,
\[
                     a_{bu}=a_{bv}=0,\qquad a_{uv}=1.
\]

\pf{Type III}
Add a vertex $w$ with all labels at $w$ equal to 1. Take a triple
$T$ consisting of one vertex from each of $A,B,C$ and change the
three labels within $T$ to zero.

We prove in \secref{moves} that all three types are exceptional.
For now observe why the condition on $z$ in type I is necessary.
If $G$ is one of the clean sets and $a_{zg}=c$ for all $g\in G$,
the switch
\begin{equation}\label{isolate}
                 t_G=\ind G+(1+c)\ind{\{z\}}
\end{equation}
isolates $G$. The remaining $2k+1$ vertices cannot contain $k+1$
disjoint edges.

\begin{lem}\label{entry}
Let $|V|=3m+d$, where $d=1,2$ and $m\ge4$. Suppose $\mu(V)\le m$
and that after marking an admissible pair $h$ we have $\mu(V)>m$.
Then $d=1$. Moreover, for $k=m$ there is an assignment of all the
marked labels, including the label of $h$, giving a labeling of
type~I or~II.
\end{lem}

For $d=2$ this is the Marking Lemma. For $d=1$ the point is that
one of the assignments must already account for the failure of the
bound. A priori the switch could depend on the assignment.

\begin{proof}
Choose a switch $P$ giving the bound $m$ before marking $h$.
By admissibility there is a switch $Q$ giving the bound $m-1$ on
$V\setminus h$. Use the notation of \secref{compare} for these two
switches, keeping the old marks. Add both ends of $h$ to the deleted
set $T$ of the second decomposition. Thus $\delta=1$ and
$2\le t\le m+1$. The ends of $h$ belong to distinct rows, since
otherwise the first decomposition would still work.

Let us first try to combine $P$ and $Q$. If $H$ is connected we may
assume $P=Q$ on $L$ by~\eqref{agree}. Use $P$ on $V\setminus S$
and $Q$ on $V\setminus T$ and extend arbitrarily to $S\cap T$.
For a matching missing the pair $h$ the first decomposition gives
the bound $m$. For a matching containing $h$ remove that edge and
apply the second decomposition on $V\setminus h$. This gives
$1+(m-1)=m$, a contradiction.

We are left with the following two cases by Claim~\ref{components}.
In both cases we first describe the labels except for some
unspecified pairs, among which are all the marks. We assign the
marked labels at the end of the proof.

\pf{Case 1. $H$ has both an edge and an isolated vertex}
By~\eqref{est} we have
\[
                         2\le t+p+q\le 3-d.
\]
Thus $d=1$, $T=h$ and $p=q=0$. Put $k=m$ and
$\ell=|D\cap h|\le1$. With the notation of Figure~\ref{cell},
Lemma~\ref{estimate} gives
\[
       |X|=k-s,\qquad |E|=k+1-s-\ell,\qquad |Y|=k-2+s+\ell .
\]
Indeed $D$ is the disjoint union of $X,E,D\cap h$, and $C$ is
the disjoint union of $E,Y$ and has $2k-1$ vertices.

The vertices of $Y$ are singleton rows. Hence $Y$ is independent
in $G_P$ and also in $G_Q$, since $P=Q$ on $Y$. By
factor-criticality of $C$ we have $|Y|\le k-1$. Thus
$s+\ell\le1$. If $s=\ell=0$, use $Q$ outside $h$ and $P$ on $h$.
This isolates the $k$ vertices of $X$. Indeed, they are singleton
columns and in $G_P$ have no neighbors on $h$. This is a
contradiction.

If $\ell=1$, denote the end of $h$ in $D$ by $z$. In the labeling
$a^P$ we have ones between $E$ and $X$ by Lemma~\ref{estimate},
zeros within $X$, and all the vertices outside $D$ are isolated.
Switch on $V\setminus D$. We obtain three sets
\[
                    E,\quad X,\quad V\setminus D
\]
of cardinality $k$ each, with ones between different sets and
zeros within each set, except possibly within $E$. The labels
at $z$ are unrestricted.

If $s=1$, write $S=\{b\}$, $h=uv$. Use $P$ except at $b$, where
we use $Q$. Since $C\subseteq L$, $b$ is a singleton column.
On $L$ the switches differ precisely on $E$. Thus the labels from
$b$ to $E$ are now 1 and those to $X\cup Y$ are 0.
Switch on $Y\cup h$. This time we get three sets
\[
                   E,\quad X\cup\{b\},\quad Y\cup h
\]
of cardinalities $k,k,k+1$, respectively, with the same pattern of
ones and zeros except possibly within $E$ and on $bu,bv,uv$.

\pf{Case 2. $H$ has no edges}
Suppose first that $L$ lies in one column. Then
\[
           3m+d-s-t\le 2(m+1-t)+1,\qquad
           s\ge m+d-3+t.
\]
Since $s\le m$ and $t\ge2$, we get $d=1$, $s=m$, $t=2$.
Thus $L$ is the entire column and $G_P[L]$ has no edges.
As in the proof of Lemma~\ref{const} this makes the column
bipartite, a contradiction.

So $L$ is contained in a row $D$. This gives
\[
             3m+d-s-t\le 2(m-s)+1,\qquad
             t\ge m+d-1+s.
\]
If $d=2$ or $s\ge1$, then $t=m+1$, $D=L$ and $G_Q[L]$ has no
edges, again a contradiction. Hence $d=1$, $s=0$ and, writing
$k=m$, we have $t=k$ or $k+1$. Since $|L|\ge2k$ and $|D|$ is odd,
we have $|D|=2k+1$. All the vertices of $A=V\setminus D$ are
singleton rows.

If $t=k+1$, then $G_Q[L]$ has no edges. So $G_P[L]$ is a complete
bipartite graph. It admits a perfect matching, since $L$ is obtained
from $D$ by removing a single vertex $z$. Its parts therefore have
cardinalities $k,k$. Switching on $A$ in $a^P$ we get the first
description of Case~1, with $A$ in place of $E$. Here we use
$h\subset T=A\cup\{z\}$.

Let $t=k$. Then $L=D$, $T=A$. The sum of the costs of the columns
is at most one. Hence all the edges of $G_Q[D]$ lie in a set $F$
of at most three vertices. Let $M,N$ be the two level sets of
$P+Q$ on $D$, allowing an empty set, with $|M|\ge |N|$. Thus $G_P[D]$ is
complete bipartite with parts $M,N$ except possibly on pairs
contained in $F$. Since $|M|\ge k+1$, $M$ contains an edge of
$G_P$ by factor-criticality of $D$. So $|F\cap M|\ge2$.

We claim that $|N|=k$. Otherwise switch on $N$ in $a^P$. Every
edge, including the new mark $h$, is now contained in $A\cup N$
or in $F$. Since $|A\cup N|\le 2k-1$, this gives the bound
$(k-1)+1=k$, a contradiction. Also $F$ cannot be contained in
$M$, since then switching on $M$ would isolate $N$. Thus
$F=\{u,v,b\}$ with $u,v\in M$ and $b\in N$. Switching on $A$ in
$a^P$ gives the second description of Case~1, with sets $A,N,M$.

\pf{Assigning the marked labels}
In each description denote the three sets in the indicated order
by $A,B,C$. Observe that all marks are among the unspecified pairs.
Indeed, a pair joining distinct rows or distinct columns cannot be
an old mark. This also applies to the pairs from $b$ to $L$ when
$s=1$. The location of the new mark was specified in each case.
Assign 1 to all marks within $A$.

In the first description we can make $z$ mixed on each clean set.
Otherwise on some clean set $G$ all labels from $z$ are already
specified and equal. Then~\eqref{isolate} isolates $G$ even with
all marks present.

In the second description we may assume that $a_{uv}=1$. Indeed,
$uv$ is either the new mark or the only possible edge of $G_P$
within $M$, and in the latter case $M$ contains an edge.
The set $A$ cannot be clean since then switching on $A$
would isolate it. At least one of $bu,bv$ is marked or labeled 0,
since otherwise switching on $B$ would isolate $B$. Assign 0 to
the marks among $bu,bv$. If both labels are zero we have type~II.
If just $a_{bu}=0$, take $z=u$ and the three sets $A,B,C\setminus
\{u\}$. The vertex $u$ is mixed on $B$ because of $b$, and on
$C\setminus\{u\}$ because of $v$. Thus we have type~I. The case
$a_{bv}=0$, $a_{bu}=1$ is analogous.
\end{proof}

\section{Admissible pairs of the exceptional labelings}\label{moves}

In the rest of the proof of the Two Sheets Lemma we have $k\ge5$
and $|V|=3k+1$. By an $AB$-pair we mean a pair with one end in $A$
and the other in $B$. Similarly for $AC$, $BC$, etc. A triple with
one vertex in each of $A,B,C$ is called a transversal.

\begin{prop}\label{list}
The labelings of types \(\I,\II,\III\) are exceptional. Their
admissible pairs are as follows.
\begin{itemize}
\item[{\rm I.}] All pairs at $z$ and all pairs within $A$. If $A$
is clean, also all pairs within $B$ and within $C$. If $A$ is not
clean, there can be at most one additional pair. It is a $BC$-pair
and flipping it gives type~II or~III.
\item[{\rm II.}] The pairs within $A$ and the pairs within $T$.
\item[{\rm III.}] The pairs within $T$.
\end{itemize}
\end{prop}

Observe that if $P$ is good, each edge of $G_P$ is admissible.
Indeed, a matching of size $k$ missing both ends of this edge could
be enlarged by adding the edge. Thus, to prove exceptionality it
suffices to find an odd triple all three pairs of which are
inadmissible. Once we have checked the list, any transversal missing
the possible additional pair in I, or disjoint from $T$ in II and
III, will do.

\subsection*{Proof of Proposition~\ref{list} for type I}
Delete $z$ and any other vertex. We can isolate one of the clean
sets $B,C$ of size $k$ which was left untouched. This leaves only
$2k-1$ vertices. If we delete two vertices of $A$, switch on $B$.
Every remaining edge meets either $z$ or one of the $k-2$ remaining
vertices of $A$. Thus the matching number is at most $k-1$. If $A$
is clean, the same argument applies to $B$ and $C$.

Suppose $A$ is not clean. Delete two vertices of $B$. Take
$a_1,a_2\in A$ with label 1 between them, and $c_1,c_2\in C$
with different labels to $z$. We claim that after any switch there
are two disjoint edges on these four vertices and $z$. Indeed, if
$a_1a_2$ remains an edge, take also an edge of the odd triple
$zc_1c_2$. Otherwise the values of the switch at $a_1,a_2$ are
different. Recall that vertices in different sets are joined after
switching if and only if the values of the switch at them coincide.
Thus if the values at $c_1,c_2$ differ, match them to $a_1,a_2$.
If they coincide, one of $zc_1,zc_2$ is an edge. Take it and match
the other $c_i$ to one of $a_1,a_2$. The remaining vertices split
into $k-2$ odd transversals, each giving another edge. Hence the
deleted pair is inadmissible. The case of two vertices of $C$ is
analogous.

\pf{Pairs between different sets}
Delete a vertex from each of two sets $G,H$, leaving $G',H'$,
and denote the third set by $J$. Suppose the pair is admissible.
Choose a switch $t$ on the remaining vertices with matching number
at most $k-1$. We may assume $t_z=0$. In the switched graph
\begin{itemize}
\item[(i)] $z$ has no neighbor in $J$, since such an edge would
leave $k-1$ disjoint odd transversals. In particular $t_j=a_{zj}$
for $j\in J$.
\item[(ii)] No five vertices $z,g,h,j,j'$, where $g\in G'$,
$h\in H'$, $j,j'\in J$, span two disjoint edges. Indeed, the
remaining vertices split into $k-2$ odd transversals.
\end{itemize}

Suppose there is an edge within $J$. Then by (ii) there are no edges
between $G'$ and $H'$ or from $z$ to either set. Hence $t$ takes
constant and opposite values on $G',H'$. Also $t$ is constant on
$J$, since otherwise we can match a vertex of $G'$ and a vertex of
$H'$ to two distinct vertices of $J$, contradicting (ii).

This already implies that $J$ was not clean. Indeed, if it was clean,
by (i) and the assumption on $z$, $t$ takes both values on $J$.
Thus there is an edge within $J$ after switching and we have just
proved that $t$ is constant there. Hence $J=A$ and the two deleted
vertices are $b\in B$, $c\in C$. Write $B'=B\setminus\{b\}$,
$C'=C\setminus\{c\}$.

\pf{Case 1. There is an edge within $A$ after switching}
By the above, before switching the labels from $z$ are constant on
each of $A,B',C'$ and opposite on $B',C'$. Thus $b,c$ are the
unique exceptions to constancy on $B,C$, respectively. Switching
at $z$ and interchanging $B,C$ if necessary, we may assume that
the labels from $z$ are 1 on $A\cup B'$ and 0 on $C'$. Now flip
$bc$. We get type~II with sets $A,B,C\cup\{z\}$ and $T=\{b,c,z\}$.

\pf{Case 2. There are no edges within $A$ after switching}
Since $A$ was not clean, $t$ takes both values on $A$. For any
$g\in B',h\in C'$ we have $t_g=t_h$, and this common value is
taken at just one vertex $w$ of $A$. Otherwise we can match $g,h$
to distinct vertices of $A$, contradicting (ii). There is no edge
from $z$ to $B'$ or $C'$, since we could then match a vertex of
the other set to $w$. Thus again $b,c$ are the unique exceptions
on $B,C$.

Extend $t$ to $b,c$ by the common value on $B'\cup C'$. In the
labeling $a^t$ the pairs labeled 1 are precisely
\[
             \text{all $BC$-pairs},\quad
             wi\ (i\in B\cup C),\quad zb,\ zc .
\]
Flip $bc$ and switch on $(A\setminus\{w\})\cup\{z\}$. We get
type~III with $z$ replacing $w$ in $A$, extra vertex $w$, and
$T=\{z,b,c\}$.

In either case $b,c$ are uniquely determined by the labels from $z$.
This proves the assertion for type~I. \hfill$\square$

\subsection*{Two observations about matchings}
For the other two types we shall use the following simple lemma.

\begin{lem}\label{tests}
Let $D,U$ be disjoint sets with all $DU$-pairs labeled 1.
In either of the following two cases every switch leaves a matching
of size $k$ on $D\cup U$.
\begin{itemize}
\item[(a)] $|D|=k-1$, $|U|=2k$. The graph of pairs labeled 1
on $U$ has a perfect matching and a vertex of degree less than $k$.
\item[(b)] $|D|=k$ and some pair within $D$ has label 1.
The set $U$ splits into $k-2$ pairs labeled 1 and one odd triple.
\end{itemize}
\end{lem}
\begin{proof}
(a) Fix a perfect matching on $U$ as in the statement. If after
switching one of its edges remains, take it. Join each of the other
$k-1$ pairs to a different vertex of $D$ to get $k-1$ disjoint odd
triples.

Otherwise the ends of each matched pair have different switch values.
Thus $k$ vertices of $U$ have each value. The vertex of degree less
than $k$ has an original nonneighbor of the opposite value. These
two vertices now form an edge. After removing them there are $k-1$
vertices of each value in $U$. Match the vertices of $D$ to vertices
of $U$ with equal values.

(b) Take a pair $ij$ labeled 1 in $D$. Use the other vertices of
$D$ and the $k-2$ pairs in $U$ to form $k-2$ disjoint odd triples.
On the remaining five vertices take an edge of the original odd
triple in $U$. If $ij$ remains an edge we are done. Otherwise the
switch values at $i,j$ are different and the unused vertex of the
triple can be matched to one of them.
\end{proof}

\subsection*{Proof of Proposition~\ref{list} for type II}
Recall that $|A|=|B|=k$, $|C|=k+1$, $T=\{b,u,v\}$ with $b\in B$,
$u,v\in C$. Delete two vertices of $A$ and switch on $B$.
All the edges missing the remaining $k-2$ vertices of $A$ are
contained in $T$. Thus the deleted pair is admissible. Deleting
$u,v$ we can isolate $B$. Deleting $b$ and one of $u,v$ we can
isolate the remaining $k$ vertices of $C$.

Suppose exactly one of the two deleted vertices is in $A$. Apply
Lemma~\ref{tests}(a) with $D$ the remaining part of $A$ and $U$
the remaining part of $B\cup C$. To get a perfect matching of $U$
proceed as follows. If we deleted a vertex of $B$, take $uv$ and
match the rest of $C$ to the rest of $B$. If we deleted a vertex
of $C$, match $b$ to a remaining vertex of $C\setminus\{u,v\}$
and complete the matching between the two sets. The degree of $b$
in $U$ is less than $k$ if $b$ is present. If we deleted $b$, take
any vertex of $C\setminus\{u,v\}$ instead.

It remains to consider the case when neither deleted vertex is in
$A$ and at most one is in $T$. We apply Lemma~\ref{tests}(b)
with $D=A$. Any triple in $B\cup C$ containing at least two
vertices of $T$ is odd. Indeed, before changing the three labels in
$T$ all triples in $B\cup C$ were even, and we changed one or
three labels of such a triple. Choose the odd triple as follows.
\begin{itemize}
\item If both deleted vertices lie in $B$, take $u,v$ and another
vertex of $C$.
\item If both lie in $C$, take $b$, another vertex of $B$ and a
remaining vertex of $\{u,v\}$.
\item If one lies in each set, take one vertex of $B$, choosing $b$
if possible, and two vertices of $C$, including all remaining vertices
of $\{u,v\}$.
\end{itemize}
In all three cases $k-2$ vertices are left in each of $B,C$ and all
labels between them are 1. This proves the assertion. \hfill$\square$

\subsection*{Proof of Proposition~\ref{list} for type III}
Deleting two vertices of $T$ we can isolate the set among $A,B,C$
from which no vertex was deleted. Suppose now that we deleted at
most one vertex of $T$. Renumbering the sets if necessary, assume
no vertex of $A$ was deleted. Write $T=\{a_0,b,c\}$ with $a_0\in A$,
$b\in B$, $c\in C$.

Switch at $a_0$. Apply Lemma~\ref{tests}(a) with
$D=A\setminus\{a_0\}$ and $U$ the other $2k$ remaining vertices.
Indeed, all labels between $D$ and $U$ are 1, and the only possible
neighbors of $a_0$ in $U$ are $b,c$. Match $a_0$ to one of these
on the larger of the two sides $B,C$ after deletion. If the sizes
differ, the larger side is intact. In case of equality at least
one of $b,c$ is present. If $w$ is present, match it to a vertex
on the now larger side. Equal numbers of vertices remain on the
two sides. Since at least one of $b,c$ has been used or deleted,
all the remaining labels between the sides are 1. This gives
the required perfect matching. \hfill$\square$

\begin{cor}\label{ordinary}
Suppose both ends of an admissible flip, or all four corners of
a square as in the Two Sheets Lemma~{\rm(d)}, admit good switches.
Then there is a good switch common to all of them, good even with
the flipped pairs marked.
\end{cor}
\begin{proof}
Mark the pair, or the two pairs in the prescribed order. If at some
step $\mu(V)$ first exceeds $k$, Lemma~\ref{entry} gives an
assignment of type~I or~II. By Proposition~\ref{list} this is an
exceptional labeling at one of the ends or corners, a contradiction.
\end{proof}

\subsection*{Recovering the sets from the labeling}
We shall need to know to what extent the descriptions of the three
types are unique. Observe that the graph of admissible pairs does
not change under switching.

For type~I the vertex $z$ is the unique vertex joined to all the
others in this graph. Deleting $z$ we get either three disjoint
$k$-cliques or a single $k$-clique $A$ and possibly one additional
edge, apart from isolated vertices. In the first case we recover
the three sets up to permutation. In the second, for $a_0\in A$
and $i,j$ outside $A\cup\{z\}$ the triple $a_0ij$ is odd if and
only if $i,j$ belong to different sets. This recovers $B,C$ up
to permutation. Requiring all labels between different sets to be
1 determines the switch off $z$ up to adding a constant.

For type~II the nontrivial components of the graph of admissible
pairs are a $k$-clique $A$ and a triangle $T$. Requiring ones
between $A$ and its complement determines the switch up to adding
a constant. Then $uv$ is the only pair in $T$ labeled 1. The labels
to $b$ determine to which of $B,C$ the vertices outside $A\cup T$
belong.

For type~III the only nontrivial component is the triangle $T$.
Off $T$ an odd triple is precisely a triple meeting three different
sets among $A\setminus T,B\setminus T,C\setminus T,\{w\}$. Thus
two vertices off $T$ belong to the same set if and only if no odd
triple off $T$ contains both of them. In particular we recover $w$
as the unique singleton. Requiring all labels at $w$ to be 1
determines the switch up to adding a constant. Each member of $T$
is now placed in its set by its labels to the vertices off $T$.

In particular the three types are mutually exclusive.

\section{Completion of the proof of the Two Sheets Lemma}\label{transport}

If a labeling admits a good switch, we call it \emph{ordinary}.
For an ordinary labeling we have already defined the two sheets,
see \secref{compare}. For two ordinary labelings differing by an
admissible flip we use the bijection given by
Corollaries~\ref{common} and~\ref{ordinary}. By the same corollaries
the composition around a square with four ordinary corners is the
identity, provided the assumption of Lemma~\ref{two}(d) holds.

We say that a labeling is in \emph{normal form} if it is as in the
description of its type in \secref{marking}, without any further
switching. We assign the sheets over exceptional labelings as follows.
\begin{itemize}
\item[{\rm I.}] The two possible values 0 and 1 at $z$.
\item[{\rm II, III.}] The two switches bringing the labeling to
normal form.
\end{itemize}
These sets are well defined by the end of \secref{moves}.
Switching by $s$ adds $s_z$ to the value in type~I and adds $s$
to the switch in types~II and~III.

For the moment it is not clear that we have assigned sheets to all
the labelings we need. This will follow from the descriptions of the
flips below. We shall simultaneously define the bijections and check
the assertion about squares. Namely, in each of three families of
labelings we distinguish one sheet over each labeling. Within the
family identify the distinguished sheets with one another and the
remaining sheets with one another. We have to check that this gives
the same bijection whenever there are two ways to define it.

\subsection*{Type I}
Fix the sets $A,B,C$ and the vertex $z$. Allow arbitrary changes
of the labels within $A$ and at $z$. Whenever the labeling is of
type~I distinguish 0 at $z$. Otherwise there is a clean set $G$
among $A,B,C$ on which the labels from $z$ are constant. Then
the labeling is ordinary. Identify the class of $t_G$ defined
in~\eqref{isolate} with its value at $z$ and the other class with
the other value. Again distinguish the sheet corresponding to 0.

Let us check that the choice of $G$ is immaterial. Suppose both
$G$ and $H$ can be used, $G\ne H$. If the values of $t_G,t_H$ at
$z$ differ, then the switches differ on $2k+1$ vertices, so their
classes are opposite by Claim~\ref{cover}. If the values coincide,
the switches differ on $G\cup H$. Since $t_G$ isolates $G$, the
edges across this cut in $G_{t_G}$ can be covered by $H$. Similarly
for $t_H$ they can be covered by $G$. Thus the two classes coincide,
again by Claim~\ref{cover}.

A flip within $A$ or at $z$ can affect the above condition on only
one of the sets. Moreover, the affected set cannot satisfy the
condition both before and after the flip. Thus if both labelings
are ordinary, a set $G$ with unchanged $t_G$ can be used on both
sides. This proves agreement with the bijection already defined.
For an edge of the family with a type~I end, the sets and $z$ are
determined at that end up to the permutations described above.
These permutations do not affect the rule. Switching at $z$ changes
the identifying value at $z$ by 1. This switch and addition of
$\one$ account for all choices of normalization.

\subsection*{Type II}
Start with a labeling in normal form of type~II. Vary the labels
within $A$ and within $T$. Write the latter in the order
$a_{bu},a_{bv},a_{uv}$. Initially we have $001$.
If $A$ is clean, $\ind A$ isolates $A$ and we distinguish $\cl A$
for all eight choices of the three labels. Otherwise use the following
table. A bar denotes the opposite sheet. At type~II, $0$ denotes
the zero switch, and at type~I it denotes 0 at the extra vertex.
\[
\renewcommand{\arraystretch}{1.2}
\begin{array}{c|c|c|c|c}
\text{labels}&001&101,\ 011&000,\ 100,\ 010&110,\ 111\\ \hline
\text{sheet}&0\text{ at II}&0\text{ at I}&\overline{\cl C}&\cl B
\end{array}
\]

Here is the reason for the bar in the table. Consider the two ways
of going from $001$ to $100$ in the following square.
\[
\begin{array}{ccc}
 001&\longrightarrow&101\\
 \big\downarrow&&\big\downarrow\\
 000&\longrightarrow&100
\end{array}
\]
At $101$ we have type~I with extra vertex $v$ and sets
$A,B,C\setminus\{v\}$. At $100$ the labels from $v$ to
$C\setminus\{v\}$ are all zero. Hence the isolating switch of
type~I is $\ind C$. Its value at $v$ is 1. So 0 at $v$ must go
to the class \emph{opposite} to $\cl C$. On the other hand
$\ind C$ works throughout the bottom edge of the square. In fact,
whenever $a_{uv}=0$, after switching on $C$ all edges are within
$A\cup B$ except possibly $bu,bv$. Since these two pairs have a
common end in $A\cup B$, the matching number is at most $k$.
Thus we must also distinguish $\overline{\cl C}$ at $000$.

Let us check the remaining identifications. Going from $101$ to
$111$ we isolate $B$ by $\ind B$, which takes value 0 at $v$.
The case of $011$ is analogous with $u$ in place of $v$. At
$110$ both $\ind B$ and $\ind C$ work, and
$\cl B=\overline{\cl C}$ since $|B\cup C|=2k+1$. This checks
all the flips of the three pairs when $A$ is not clean.

A flip within $A$ which leaves $A$ nonclean preserves the indicated
choices. Indeed the normalization at $001$, the extra vertex at
$101,011$ and the indicated good switches in the other cases stay
the same. If $A$ becomes clean, the identification at $001$ is
defined by the rule above. At $101,011$ the switch $\ind A$ has
value 0 at the extra vertex. In the remaining cases we use
$\cl A=\overline{\cl C}$ whenever $a_{uv}=0$, since
$|A\cup C|=2k+1$, and $\cl A=\cl B$ whenever $B$ can be isolated,
using the two covers $B,A$ as for type~I. This proves compatibility
with both preceding rules.

\subsection*{Type III}
Start with a labeling in normal form of type~III and vary the three
labels in $T$. When all three are zero, distinguish the zero switch.
When just one is 1, we have type~I. Indeed, let $z$ be the vertex
of $T$ opposite the pair labeled 1. Replace $z$ in its set by $w$.
In this set the pairs labeled 1 form a star with center $w$, and
$z$ is mixed on both other sets. Distinguish 0 at $z$.

When two labels are 1, take the original set $G$ containing the
vertex of $T$ opposite the remaining pair labeled 0. Switching
on $G$ isolates $G$. Distinguish $\cl G$. To see that this agrees
with the type~I rule, write $T=\{a_0,b,c\}$ in the order $A,B,C$
and suppose that $bc$ is the remaining pair labeled 0. Then
$G=A$. The preceding extra vertex was either $b$ or $c$. Both
have constant label 1 to $A$, so in either case $t_A=\ind A$
has value 0 at the extra vertex. Finally, when all three labels
are 1, each of $\ind A,\ind B,\ind C$ works and the three classes
coincide by the same two-cover argument as for type~I.
This also checks the flips between ordinary labelings in this family.

\subsection*{Proof that the above rules suffice}
First, the ordinary labelings and the three types are closed under
admissible flips. Indeed, suppose an admissible flip takes an ordinary
labeling to an exceptional one. Mark the flipped pair. The bound
$\mu(V)\le k$ fails with this mark, so Lemma~\ref{entry} gives an
assignment of type~I or~II. It must be the new labeling. For type~I
an admissible flip between two different sets gives type~II or~III
by Proposition~\ref{list}. All remaining flips belong to the three
families just considered, by the same proposition.

For a flip with an end of type~II or~III use the family of that end.
For a flip with an end of type~I and no end of type~II or~III use the
first family. To do this in arbitrary coordinates, bring the exceptional
end to normal form, applying the same switch to both ends, and undo
the switch after the identification. For types~II and~III the only
other normalizing switch is the complementary one. This interchanges
the two sheets at both ends. In a flip between two labelings of
type~II only a label in $A$ changes, so either end gives the same
normalization. For type~I we checked independence of normalization
above. Consequently all our bijections commute with switches.

Consider now a square as in Lemma~\ref{two}(d). If one corner is
of type~II or~III, both pairs flipped at this corner, and hence the
whole square, are in the corresponding family. The distinguished
sheets agree along all four sides by the checks above. Suppose the
only exceptional corners are of type~I and start at one of them.
Neither flip is between different sets. The two flips cannot be
internal to two different sets. Indeed, this would require all three
sets to be clean. After the first flip we would still have type~I,
now with precisely one nonclean set, making the second flip
inadmissible. Hence the whole square belongs to the first family.
The case of four ordinary corners was proved at the beginning of
this section. This completes the proof of the Two Sheets Lemma.
\hfill$\square$

\section{Proof of the Packing Lemma}\label{packing}

We return to integer labels. Let $T_1,\ldots,T_m$ be a collection
of pairwise disjoint active triples of maximum cardinality on $V$.
Denote by $U$ the set of unused vertices. By assumption $|U|\ge3$.
We are going to choose one edge of each $T_i$ so that the resulting
matching is a maximum matching in the graph of nonzero labels after
a suitable switch.

\subsection*{Choosing the switch}
Every triple in $U$ is inactive. Fix $o\in U$, put $c_{oo}=0$
and switch by $b_i=c_{oi}$ on $U$ and $b_i=0$ elsewhere. Then
all labels within $U$ are zero. For $i\notin U$, if some integer
occurs strictly more than $|U|/2$ times in the row
$(c_{iu})_{u\in U}$, subtract it from the whole row, changing the
opposite entries accordingly. This too is a switch. We keep the
notation $c$ for the resulting labels. Thus
\begin{equation}\label{majority}
 c_{uv}=0\quad(u,v\in U),\qquad
 |\{u\in U:c_{iu}=\lambda\}|\le |U|/2
             \quad(\lambda\ne0).
\end{equation}
Write $G$ for the graph of nonzero labels.

\subsection*{Choosing the edges}
Call a vertex $u\in U$ an \emph{extension} of a pair $ij$ outside
$U$ if $iju$ is active.

\begin{claim}\label{choose}
In each $T_i$ there is an edge $e_i$ of $G$ having at least two
extensions. The vertex $w_i$ of $T_i$ opposite $e_i$ has no
neighbors in $U$.
\end{claim}

\begin{proof}
Denote the vertices of $T_i$ by $1,2,3$. For $d=1,2,3$ denote by
$A_d$ the set of extensions of the pair opposite $d$. Then
$A_1\cup A_2\cup A_3=U$. Indeed, adding the cyclic sums of
$12u,23u,31u$ we get the nonzero cyclic sum of $123$.

If $u\in A_d$, the row of $d$ is constant on $U\setminus\{u\}$.
Otherwise two vertices $v,w$ there with $c_{dv}\ne c_{dw}$ form
an active triple with $d$. This triple and the triple obtained by
replacing $d$ by $u$ in $T_i$ contradict maximality. By~\eqref{majority}
the constant is zero. In particular, if $|A_d|\ge2$, the whole row
of $d$ on $U$ is zero.

We claim that some $A_d$ has at least two elements. Otherwise
$|U|=3$ and the three sets are distinct singletons $\{u_d\}$.
Since $c_{2u_1}=c_{3u_1}=0$ and $12u_1,13u_1$ are inactive,
we have $c_{12}=c_{1u_1}=c_{13}$. Arguing cyclically we get
\[
           c_{12}=c_{13},\qquad c_{23}=c_{21},\qquad
           c_{31}=c_{32}.
\]
Thus $c_{12}=-c_{12}$, so all three labels are zero, a contradiction.
This is where it matters that we have not yet reduced the labels
modulo two.

Suppose $|A_1|\ge2$. If $c_{23}\ne0$ take $e_i=23$. Otherwise
one of the pairs $1j$ has nonzero label. For $u\in U$ the cyclic
sum on $1ju$ equals $c_{1j}+c_{ju}$, since the row of 1 vanishes
on $U$. By~\eqref{majority} this is nonzero for at least
$\lceil |U|/2\rceil\ge2$ choices of $u$. Take $e_i=1j$.
\end{proof}

The edges $e_1,\ldots,e_m$ form a matching $M$ in $G$. Its set
of unmatched vertices
\[
                         F=U\cup\{w_1,\ldots,w_m\}
\]
is independent. Indeed, the only possible edge is $w_iw_j$,
$i\ne j$. If such an edge exists, extend $e_i,e_j$ by distinct
vertices of $U$. Then $w_i,w_j$ and any third vertex of $U$ form
one more active triple. We have replaced two triples by three.

\subsection*{An augmenting path}
Suppose $M$ is not a maximum matching. By Berge's lemma~\cite{Be}
there is an augmenting path. Take a shortest one and write it as
\begin{equation}\label{path}
              x,v_1,v_2,\ldots,v_{2s-1},v_{2s},y ,
\end{equation}
where $x,y\in F$ and $v_{2j-1}v_{2j}\in M$ for $1\le j\le s$.
We have $s\ge1$ since $F$ is independent. Put $a=v_1$, $b=v_{2s}$.
Denote by $I$ the indices of the $s$ matched edges of the path
and put
\[
                     F_0=U\cup\{w_i:i\in I\}.
\]
Among the shortest paths choose one minimizing the number of its
ends outside the corresponding $F_0$.

Here is what we would like to do. Replace the $s$ triples indexed by
$I$ by $s+1$ triples, one for each of the edges of the path outside
$M$. The difficulty is that $x$ and $y$ may belong to triples we
want to keep, and that extending an edge by an arbitrary unmatched
vertex need not give an active triple.

First keep the triples $T_i$, $i\notin I$, with the following
modification. If $w_i$ is an end of the path replace it in $T_i$
by an extension of $e_i$ in $U$ distinct from $x,y$. There are at
least two extensions by Claim~\ref{choose}. If two replacements
are needed, neither $x$ nor $y$ is in $U$, so distinct extensions
can be used.

Denote the remaining vertices of $F$ by $R$. I.e., we add to $F_0$
the ends outside it and remove the vertices of $U$ used for the
replacements. Thus $x,y\in R$, $R\setminus\{x,y\}\subseteq F_0$
and $|R|=|U|+s\ge s+3$. By our choice of the path,
\begin{equation}\label{short}
 \begin{split}
 x\notin F_0&\ \Longrightarrow\ a\text{ has no neighbor in }F_0\setminus\{y\},\\
 y\notin F_0&\ \Longrightarrow\ b\text{ has no neighbor in }F_0\setminus\{x\}.
 \end{split}
\end{equation}
Indeed, such a neighbor could replace the corresponding end of the
path without changing $I$.

\begin{claim}\label{pairs}
There are four distinct vertices $u,u',v,v'$ of $R$ such that
$c_{au}\ne c_{au'}$ and $c_{bv}\ne c_{bv'}$.
\end{claim}

\begin{proof}
If both ends are outside $F_0$, take $u=x$, $v=y$ and any two
remaining vertices as $u',v'$, using~\eqref{short}.

Suppose only $x$ is outside $F_0$. Take $v=y$. Since $c_{by}\ne0$
and only one vertex of $U$ was used for a replacement,
by~\eqref{majority} there is a $v'\in U\cap R$ with
$c_{bv'}\ne c_{by}$. Take $u=x$ and any remaining vertex as $u'$.
Use~\eqref{short} again. The case when only $y$ is outside $F_0$
is analogous.

Suppose $x,y\in F_0$. Then $R=F_0$. Both rows are nonconstant on
$R$ by~\eqref{majority} and $c_{ax},c_{by}\ne0$.

We use the following elementary observation. Given two nonconstant
functions on a set of at least four elements, we can choose two
disjoint pairs on which the respective functions are nonconstant,
unless both functions are constant off the same element. Indeed,
if the first function is constant off one element, choose a pair
for the second function avoiding this element, and then use the
element for the first pair. Otherwise there are two disjoint pairs
on each of which the first function is nonconstant. To find them,
match two elements of a largest level set to two elements outside
it, or take any four elements if the function is injective.
If neither pair works, the second function is constant on the
complement of each pair. The complements intersect unless there
are just four elements. In the latter case the second function has
different constant values on the two pairs. Take a pair meeting
both pairs on which the first function is nonconstant. Its
complement works for the second function.

In our case a row constant off one element must be zero there
by~\eqref{majority}. Hence the exceptional elements for the two
rows would have to be $x,y$, respectively, which are distinct.
\end{proof}

Since $F$ is independent, Claim~\ref{pairs} gives two disjoint
active triples $auu'$ and $bvv'$. It remains to extend the $s-1$
pairs
\[
                     v_{2j}v_{2j+1},\qquad 1\le j<s.
\]
Let $z$ be any remaining vertex of $R$. Then $z$ is adjacent to
neither end of any of these pairs. Indeed, at least one of $u,u'$,
say $u$, is a neighbor of $a$. If $z$ were adjacent to $v_{2j}$,
the path $u,v_1,\ldots,v_{2j},z$ would be a shorter augmenting
path for $M$. For $v_{2j+1}$ argue from the other end.

Thus the cyclic sum on $v_{2j}v_{2j+1}z$ is just the nonzero
label of $v_{2j}v_{2j+1}$. Since $|R|-4\ge s-1$, we can use a
different $z$ for each of the $s-1$ pairs.
Together with the triples kept outside $I$ we get
\[
                       (m-s)+2+(s-1)=m+1
\]
disjoint active triples, a contradiction. This proves the Packing
Lemma and completes the proof of Theorem~\ref{main}. \hfill$\square$

\begin{rem}
Why did we use integer labels in the Packing Lemma? Here is a
counterexample to its analogue modulo two. On the six vertices
$1,2,3,x_1,x_2,x_3$ put ones on the edges of $123$ and on the
three pairs $ix_i$, and zeros elsewhere. The odd triples are
\[
         123,\qquad ijx_l\quad(\{i,j,l\}=\{1,2,3\}),\qquad
         ix_ix_j\quad(i\ne j).
\]
No two of them are disjoint, and each pair belongs to exactly
two odd triples. Suppose that after switching no two edges labeled
1 are disjoint. Then either all such edges have a common vertex
or they form a triangle. In the first case every odd triple
contains this vertex, and in the second each edge of the triangle
belongs to four odd triples. Both are impossible.
\end{rem}


\begin{thebibliography}{99}

\bibitem{AKS}
S.~Avvakumov, R.~Karasev and A.~Skopenkov,
\emph{Stronger counterexamples to the topological Tverberg conjecture},
Combinatorica \textbf{43} (2023), 717--727. \arx{1908.08731}.

\bibitem{AMSW}
S.~Avvakumov, I.~Mabillard, A.~Skopenkov and U.~Wagner,
\emph{Eliminating higher-multiplicity intersections, III. Codimension 2},
Israel J. Math. \textbf{245} (2021), 501--534. \arx{1511.03501}.

\bibitem{BB}
E.~G.~Bajm\'oczy and I.~B\'ar\'any,
\href{https://doi.org/10.1007/BF01896131}{\emph{On a common generalization of
Borsuk's and Radon's theorem}},
Acta Math. Acad. Sci. Hungar. \textbf{34} (1979), 347--350.

\bibitem{BSS}
I.~B\'ar\'any, S.~B.~Shlosman and A.~Sz\H ucs,
\emph{On a topological generalization of a theorem of Tverberg},
J. London Math. Soc. (2) \textbf{23} (1981), 158--164.

\bibitem{Be}
C.~Berge,
\href{https://doi.org/10.1073/pnas.43.9.842}{\emph{Two theorems in graph theory}},
Proc. Natl. Acad. Sci. USA \textbf{43} (1957), 842--844.

\bibitem{Bi}
B.~J.~Birch,
\href{https://doi.org/10.1017/S0305004100034071}{\emph{On $3N$ points in a plane}},
Proc. Cambridge Philos. Soc. \textbf{55} (1959), 289--293.

\bibitem{BFZ}
P.~V.~M.~Blagojevi\'c, F.~Frick and G.~M.~Ziegler,
\emph{Tverberg plus constraints}, Bull. Lond. Math. Soc.
\textbf{46} (2014), 953--967. \arx{1401.0690}.

\bibitem{BFZ2}
P.~V.~M.~Blagojevi\'c, F.~Frick and G.~M.~Ziegler,
\emph{Barycenters of polytope skeleta and counterexamples to the
topological Tverberg conjecture, via constraints},
J. Eur. Math. Soc. \textbf{21} (2019), 2107--2116. \arx{1510.07984}.

\bibitem{Fr}
F.~Frick, \emph{Counterexamples to the topological Tverberg conjecture},
Oberwolfach Rep. \textbf{12} (2015), 318--321. \arx{1502.00947}.

\bibitem{FS}
F.~Frick and P.~Sober\'on,
\emph{The topological Tverberg problem beyond prime powers},
\arx{2005.05251v2} (2023), with erratum.

\bibitem{GS}
P.~M.~Gruber and R.~Schneider, \emph{Problems in geometric convexity},
in \emph{Contributions to Geometry} (Siegen, 1978), Birkh\"auser,
Basel, 1979, 255--278.

\bibitem{MW}
I.~Mabillard and U.~Wagner,
\emph{Eliminating higher-multiplicity intersections, I. A Whitney
trick for Tverberg-type problems}, \arx{1508.02349} (2015).

\bibitem{Oz}
M.~\"Ozayd{\i}n,
\href{https://minds.wisconsin.edu/handle/1793/63829}{\emph{Equivariant maps for
the symmetric group}}, preprint, University of Wisconsin--Madison, 1987.

\bibitem{Sc}
T.~Sch\"oneborn, \emph{On the topological Tverberg theorem},
Diplomarbeit, TU Berlin, 2004. \arx{math/0405393}.

\bibitem{SZ}
T.~Sch\"oneborn and G.~M.~Ziegler,
\href{https://doi.org/10.1016/j.jcta.2005.01.005}{\emph{The topological Tverberg
theorem and winding numbers}},
J. Combin. Theory Ser. A \textbf{112} (2005), 82--104. \arx{math/0409081}.

\bibitem{Sch}
A.~Schrijver, \emph{Combinatorial Optimization. Polyhedra and
Efficiency}, Algorithms and Combinatorics \textbf{24}, Springer, Berlin, 2003.

\bibitem{Se}
J.~J.~Seidel, \emph{A survey of two-graphs}, in \emph{Teorie
combinatorie} (Rome, 1973), Tomo I, Accad. Naz. Lincei, Rome, 1976,
481--511.

\bibitem{Sk}
A.~Skopenkov, \emph{Invariants of graph drawings in the plane},
\arx{1805.10237v3} (2020).

\bibitem{Tv}
H.~Tverberg, \emph{A generalization of Radon's theorem},
J. London Math. Soc. \textbf{41} (1966), 123--128.

\bibitem{Vo}
A.~Yu.~Volovikov,
\href{https://doi.org/10.1007/BF02308547}{\emph{On a topological generalization
of the Tverberg theorem}}, Math. Notes \textbf{59} (1996), 324--326.

\bibitem{Za}
T.~Zaslavsky,
\href{https://doi.org/10.1016/0095-8956(89)90063-4}{\emph{Biased graphs.
I. Bias, balance, and gains}},
J. Combin. Theory Ser. B \textbf{47} (1989), 32--52.

\end{thebibliography}
\end{document}